\pdfoutput=1
\documentclass[11pt,letterpaper]{article}
\pdftrailerid{}
\usepackage[margin=1in]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern,microtype,amsmath,amssymb,amsthm,mathtools}
\usepackage{xcolor}
\definecolor{ink}{HTML}{144D64}
\usepackage[colorlinks=true,linkcolor=ink,citecolor=ink,urlcolor=ink,bookmarksnumbered=true]{hyperref}
\usepackage{bookmark}
\hypersetup{pdftitle={Spin-glass order in a transverse field on sparse graphs of growing girth},pdfauthor={Yan Ru Pei},pdfsubject={Working paper, v1},pdfkeywords={quantum spin glasses, transverse-field Ising model, site overlap, sparse graphs, girth, local weak convergence}}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newcommand{\E}{\mathbb E}
\newcommand{\Prob}{\mathbb P}
\newcommand{\doi}[1]{\href{https://doi.org/#1}{\texttt{#1}}}
\newcommand{\paperdoi}{\\[3pt]\small\doi{10.5281/zenodo.25468596}}
\newcommand{\arxiv}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\newcommand{\av}[1]{\langle #1\rangle}
\newcommand{\ind}{\mathbf{1}}
\DeclareMathOperator{\Tr}{Tr}
\makeatletter\g@addto@macro\bfseries{\boldmath}\makeatother
\title{\bfseries Spin-glass order in a transverse field\\on sparse graphs of growing girth}
\author{Yan Ru Pei\\[2pt]\small Independent researcher, USA\quad
\href{https://orcid.org/0000-0002-6999-3691}{\small ORCID 0000-0002-6999-3691}}
\date{\normalsize December 2026\quad Working paper, v1\paperdoi}
\begin{document}
\maketitle
\begin{abstract}
We construct connected graphs of maximum degree three and diverging girth
on which the Gaussian Ising spin glass has a positive lower limit for
the disorder mean of the squared site overlap. The result holds at low
positive temperature with a small fixed transverse field, including zero.
One deterministic graph sequence works for any prescribed countable set
of parameter pairs in an explicit region. A second sequence has exactly
the same distribution of unmarked neighborhoods around a uniform vertex
up to radii tending to infinity, yet its mean squared overlap tends to
zero at every fixed positive temperature and finite transverse field.
Both conclusions extend to two Duhamel averages. The construction inserts
a random bond between unused half-edges. Comparing its mean energy with
a bound on the total interaction energy bounds the probability, over pairings,
that the disorder mean of the squared overlap is small after all short
cycles are removed.
\end{abstract}

\section{Site overlap on sparse graphs}

A spin glass can have large squared correlations across individual bonds
without correlations of comparable size between two uniformly chosen
sites. The distinction matters on a graph of bounded degree, where the
fraction of pairs joined by an edge vanishes. We show that correlations
between uniform sites can remain large on average even when every
bounded neighborhood is eventually a tree. We then change the global
arrangement of the graph to make these correlations small while preserving
the exact laws of growing neighborhoods.

Let $G=(V,E)$ be a finite simple graph with $N=|V|$. On
$(\mathbb C^2)^{\otimes V}$ let $X_i,Z_i$ denote Pauli matrices acting at
site $i$. Take independent standard normal bonds $J_e$ and set
\[
 M=\sum_{\{i,j\}\in E}J_{\{i,j\}}Z_i Z_j,\qquad
 H=-M-\Gamma\sum_{i\in V} X_i .
\]
There is no longitudinal field. At finite inverse temperature $\beta\ge0$
and finite transverse field $\Gamma\ge0$, write $K=\beta H$,
$D=e^{-K}/\Tr e^{-K}$ and $\av{A}=\Tr(DA)$. Two independent replicas
at the same disorder have density matrix $D\otimes D$. Their site overlap
and its disorder-averaged second moment are
\begin{equation}\label{eq:overlap}
 R=\frac{1}{N}\sum_i Z_i^{(1)} Z_i^{(2)},\qquad
 Q(G)=\E_J\av{R^2}_{\otimes}
 =\frac{1}{N^2}\sum_{i,j}\E_J\av{Z_i Z_j}^2 .
\end{equation}
We use the term \emph{order} for a positive lower limit of $Q$ along
a graph sequence. All site pairs enter \eqref{eq:overlap}, including the
diagonal pairs, which contribute $1/N$.

Write the normalized Duhamel product as
$(A;B)=\int_0^1\Tr(D^{1-t}A D^t B)\,dt$. Replacing $D$ by $D\otimes D$
defines its replica version. We will study
\[
 Q_{\rm rep}(G)=\E_J(R;R)_{\otimes},\qquad
 Q_{\rm site}(G)=\frac{1}{N^2}\sum_{i,j}\E_J(Z_i;Z_j)^2 .
\]
At $\Gamma=0$ all three statistics coincide with the classical Ising
overlap second moment. We suppress $\beta,\Gamma$ in their notation.

To specify the parameter region, let $J$ be a single standard normal
variable. Put $\lambda=5/4$ and
\begin{equation}\label{eq:constants}
 a=\E |J|,\qquad u=\E[J\tanh(\beta J)],\qquad
 v=\inf_{r>0}\frac{\E\log\cosh(rJ)+\lambda^{-1}\log 2}{r}.
\end{equation}
The number $v$ bounds the mean of $M$ per proposed edge when there
are $\lambda$ proposals per vertex. Call a pair
$(\beta,\Gamma)$ with $0<\beta<\infty$ and $0\le\Gamma<\infty$
\emph{admissible} if it satisfies one or both of the inequalities
\begin{align}
 1-\tfrac23\beta\Gamma &> v/u , \label{eq:first}\\
 U\coloneqq a-2\beta^{-1}\log 2-4\Gamma &> v . \label{eq:second}
\end{align}

\begin{theorem}\label{thm:main}
For any prescribed countable set $\mathcal P$ of admissible pairs, there
exist two deterministic sequences $(G_\ell)$ and $(H_\ell)$ of finite
connected simple graphs of maximum degree at most three, with both
vertex counts and both girths tending to infinity, such that
\begin{enumerate}
\item For each $(\beta,\Gamma)\in\mathcal P$,
$\liminf_{\ell\to\infty} Q(G_\ell)>0$.
\item For each fixed finite $\beta,\Gamma\ge0$,
$\lim_{\ell\to\infty} Q(H_\ell)=0$.
\item There are integers $r_\ell\to\infty$ such that for every
$0\le r\le r_\ell$ the rooted induced radius-$r$ balls about uniform
vertices in $G_\ell$ and $H_\ell$ have identical laws as unmarked rooted
graphs. Both sequences have the same local weak limit.
\end{enumerate}
The first two assertions hold on the same sequences with $Q$ replaced
by either $Q_{\rm rep}$ or $Q_{\rm site}$.
\end{theorem}

In particular, every fixed
\[
 0\le\Gamma<(a-v)/4
\]
is admissible at all sufficiently large finite $\beta$ by
\eqref{eq:second}. Indeed, the quotient defining $v$ is continuous and
positive, tends to infinity at zero and tends to $a$ at infinity. Since
\[
 \E\log\cosh(rJ)=ra-\log 2+\E\log(1+e^{-2r|J|}),
\]
the last expectation tends to zero by dominated convergence. The
coefficient $\lambda^{-1}<1$ now gives $0<v<a$. The first criterion
permits small positive fields whenever $u>v$, and $u\to a$ as
$\beta\to\infty$.

The theorem concerns specially chosen graphs and leaves the behavior
on typical regular graphs and Euclidean lattices undecided.
The neighborhood law records only the rooted graph. No comparison of
local Gibbs states is asserted. The lower bounds can depend on the
listed pair, and the selection argument gives no simultaneous guarantee
on an uncountable region or along cooling sequences.

\subsection{Comparison with earlier work}

Leschke, Manai, Ruder and Warzel
\cite[Theorem~1 and Eqs.~(3)--(9)]{LMRW}
proved order at low temperature and small transverse field for the
quantum Sherrington--Kirkpatrick model. With their normalization of the
off-diagonal statistic $q_N$, the corresponding quantity in
\eqref{eq:overlap} is $N^{-1}+(1-N^{-1})\E_J q_N$. Their argument relates
interaction energy to correlations by Gaussian integration by parts
and controls quantum fluctuations through the Duhamel product. On the
complete graph the interaction samples all pairs. On a fixed sparse
graph the analogous identity samples only the edges. To obtain an
estimate over sites we will choose the endpoints of the last interaction
at random from a positive fraction of the available half-edges.

For the classical Gaussian glass on random regular graphs, including
degree three, Coja-Oghlan and Perkins
\cite[\S1.2, Theorems~1.1 and~1.2]{CP}
establish a decomposition into Bethe states and study the free energy.
The permitted bound on the number of parts can grow arbitrarily slowly,
but still diverges. Such a bound alone gives no positive limiting
probability for two replicas to occupy the same part, and the
decomposition does not impose nonzero magnetizations within the parts.
For the transverse-field model with symmetric sign disorder on the
degree-three Bethe lattice, Laumann, Scardicchio and Sondhi
\cite[\S\S III.2 and IV.1]{LSS} investigated the phase diagram numerically by a
quantum cavity calculation with a second-order truncation.
Our result gives a rigorous lower bound for the full site statistic
with Gaussian bonds on a sequence of graphs of diverging girth.

The geometric comparison has a precedent in Montanari, Mossel and Sly
\cite[\S2.3, discussion of Theorem~2.4]{MMS}. In discussing the ferromagnetic
Ising measure conditioned on positive total spin, they consider copies
of a graph and suggest joining them cyclically with few edges. Here a
cyclic cover gives exact agreement of rooted balls. We bound the
correlation across copies by the probability of a connection along the
cycle in a positive expansion of the quantum Gibbs trace. Locators in
these comparisons refer to the arXiv versions listed below.

\subsection{How the last bond detects order}

If two endpoints have small correlation before a new bond is inserted,
their spins can respond strongly to either sign of that bond. In
Section~\ref{sec:energy} we show that the expected contribution of the
new bond to $M$ then exceeds $v$. A local measurement of the endpoint
spin product keeps this estimate useful for fixed $\Gamma>0$ even when
$\beta\Gamma$ is large.

The difficulty is to turn this excess into a lower bound on the overlap
of a \emph{single graph} at many parameter pairs. We leave a positive
fraction of half-edges unused and measure the overlap with these
half-edges as weights. Section~\ref{sec:tail} bounds the probability
that this weighted overlap has small second moment. Two features are
essential. The rule for deleting short cycles treats all proposed edges
symmetrically, so the last proposal represents the average even on the
event of small overlap. A comparison of spin path measures then replaces
that event by one determined before the last proposal. Only at this
point can we average its endpoints freely. Section~\ref{sec:graphs}
uses the resulting probability bound to select the graphs, connect
their components and construct the locally matching sequence.

\section{The interaction energy and a new bond}\label{sec:energy}

We first compare equal-time correlations with their Duhamel versions.
The same calculation will control the response to adding a bond.

\begin{lemma}[Duhamel comparison]\label{lem:duhamel}
For any finite-dimensional Gibbs state $D=e^{-K}/\Tr e^{-K}$ with $K$
Hermitian and any Hermitian observable $A$,
\begin{equation}\label{eq:comm}
 0\le \av{A^2}-(A;A)\le
 \tfrac1{12}\av{[A,[K,A]]}.
\end{equation}
In the model of Section~1 on any graph of size $N$, for either
$Q_* = Q_{\rm rep}$ or $Q_* = Q_{\rm site}$,
\begin{equation}\label{eq:qerror}
 0\le Q-Q_*\le \frac{2\beta\Gamma}{3N}.
\end{equation}
\end{lemma}

\begin{proof}
In an eigenbasis of $K$, write $k_i$ for the eigenvalues, $d_i$ for
the corresponding weights of $D$ and $x=|k_i-k_j|/2$ for a pair of
indices. By symmetrization, $\av{A^2}$ is the sum over ordered pairs
of $(d_i+d_j)|A_{ij}|^2/2$. In $(A;A)$ each summand acquires the factor
$\tanh(x)/x$ by integration in $t$, with value one at $x=0$. In the
right-hand side of \eqref{eq:comm} its factor is $x\tanh(x)/3$,
by expanding the two commutators. The scalar upper bound follows from
\[
 x^2\sinh x-3(x\cosh x-\sinh x)\ge0 ,
\]
since the left side vanishes at zero and has derivative
$x(x\cosh x-\sinh x)\ge0$ for $x\ge0$. The lower bound follows from
$\tanh x\le x$. The spectral weights also show that the Duhamel product
is a positive definite real inner product on Hermitian matrices.

For real $b_i$ and $A=\sum_i b_i Z_i$, the diagonal interactions commute
with $A$ and
\[
 [A,[K,A]]=4\beta\Gamma\sum_i b_i^2 X_i .
\]
Thus the real symmetric matrices $C_{ij}=\av{Z_i Z_j}$ and
$F_{ij}=(Z_i;Z_j)$ satisfy $0\le F\le C$ and
$0\le C-F\le(\beta\Gamma/3)I$ in the positive semidefinite order.
Since $\Tr(C+F)\le2N$, cyclicity of trace gives
\[
 0\le\Tr(C^2-F^2)=\Tr((C-F)(C+F))
 \le (\beta\Gamma/3)\Tr(C+F)\le 2N\beta\Gamma/3.
\]
Averaging and dividing by $N^2$ proves \eqref{eq:qerror} for
$Q_{\rm site}$. For $A=R$ and the replicated Hamiltonian, each of
the $2N$ transverse terms anticommutes with one summand of $R$ and
commutes with all the others. The double commutator is therefore
$4\beta\Gamma N^{-2}\sum_i (X_i^{(1)}+X_i^{(2)})$. Its norm is at most
$8\beta\Gamma/N$, proving the remaining bound.
\end{proof}

\subsection{An upper bound for the whole graph}

For any deterministic graph on $n$ sites with at most $m=\lambda n$
edges,
\begin{equation}\label{eq:budget}
 \E_J\av{M}\le m v .
\end{equation}
Indeed, $\av M$ is bounded above by the largest eigenvalue of $M$,
which is $\max_{\sigma\in\{-1,1\}^n}M(\sigma)$, where $M(\sigma)$ is
the diagonal entry in configuration $\sigma$. For any $r>0$, bound
this maximum by $r^{-1}\log\sum_\sigma e^{r M(\sigma)}$.
Conditionally on the bond magnitudes the signs are independent and
uniform. Averaging the sum over signs gives
$2^n\prod_{e\in E}\cosh(r|J_e|)$. By Jensen's inequality,
\[
 \E_J\av{M}\le
 \frac{n\log 2+|E|\,\E\log\cosh(rJ)}{r}.
\]
Using $|E|\le m$ and optimizing over $r$ proves \eqref{eq:budget}.
This estimate applies also when the graph is chosen randomly,
independently of its bonds, by conditioning on the graph.

\subsection{A lower bound for the inserted bond}

Fix an admissible pair. Choose the constants $k,L>0$ from one applicable
line of
\begin{equation}\label{eq:kL}
 \begin{array}{c|cc}
    & k & L\\ \hline
 \eqref{eq:first} & u & 1-2\beta\Gamma/3-v/u\\[2pt]
 \eqref{eq:second} & 4U & (1-v/U)/4 .
 \end{array}
\end{equation}
For either choice, $v+kL$ will be the lower bound on the mean
contribution when the old endpoint correlation is zero.

\begin{lemma}[Response to a fresh bond]\label{lem:bond}
In a finite system as in Section~1, fix all existing bonds and choose
distinct sites $i,j$. Write $B=Z_i Z_j$ and $c=\av B$. Change $H$ to
$H-J B$ with $J$ an independent standard normal variable, writing
$\av{\cdot}_{\rm new}$ for the resulting Gibbs expectation. Then
\begin{equation}\label{eq:insert}
 \E_J\big[J\av{B}_{\rm new}\big]\ge v+k(L-c^2).
\end{equation}
\end{lemma}

\begin{proof}
For $\varepsilon=\pm1$ define
\[
 \mathcal Z_\varepsilon(s)=\Tr e^{-K+s\varepsilon B},
 \qquad f_\varepsilon(s)=\frac{d}{ds}\log\mathcal Z_\varepsilon(s),
 \qquad s\ge0 .
\]
Write $\av{\cdot}_s$ and $(\cdot\,;\cdot)_s$ for the products in the
corresponding state, keeping $\varepsilon$ implicit. Differentiation
under the trace gives
\[
 f_\varepsilon(s)=\av{\varepsilon B}_s,\qquad
 f'_\varepsilon(s)=(B;B)_s-f_\varepsilon(s)^2\ge0 .
\]
Indeed, differentiating the exponential of $T=-K+s\varepsilon B$
gives $\int_0^1 e^{(1-t)T}\varepsilon B e^{tT}\,dt$, as follows by
expanding the series. The inequality is Cauchy--Schwarz with the
identity in the Duhamel product. Since $f_\varepsilon(0)=\varepsilon c$,
the sign average $\bar f=(f_++f_-)/2$ is nonnegative. The left-hand
side of \eqref{eq:insert} equals $\E[|J|\bar f(\beta |J|)]$.

\medskip
\noindent\emph{Estimate under \eqref{eq:first}.}
Set $d=\sqrt{1-2\beta\Gamma/3}$, so $0<d\le1$. The tilt commutes with
$B$, and $[B,[K,B]]=4\beta\Gamma(X_i+X_j)$. As $B^2=I$,
Lemma~\ref{lem:duhamel} yields
\[
 f'_\varepsilon(s)\ge d^2-f_\varepsilon(s)^2 .
\]
For $|c|<d$ compare with $y'=d^2-y^2$, $y(0)=\varepsilon c$.
Indeed $(f_\varepsilon-y)'+(f_\varepsilon+y)(f_\varepsilon-y)\ge0$,
so an integrating factor gives $f_\varepsilon\ge y$. Writing
$T=\tanh(ds)$, the solution is
\[
 y(s)=\frac{\varepsilon c+dT}{1+\varepsilon cT/d}.
\]
The denominators are positive. Averaging over signs and using concavity
of $\tanh$ on the positive half-line gives
\[
 \bar f(s)\ge dT\,\frac{1-c^2/d^2}{1-c^2T^2/d^2}
 \ge (d^2-c^2)\tanh s ,
\]
since $\tanh(ds)\ge d\tanh s$. When $|c|\ge d$ the last bound follows
from $\bar f\ge0$. Hence the mean contribution is at least
$u(d^2-c^2)$, as required for the first line of \eqref{eq:kL}.

\medskip
\noindent\emph{Estimate under \eqref{eq:second}.}
We now need a bound that persists as $\beta\to\infty$ with $\Gamma$
fixed. The desired lower bound is $U(1-4c^2)$, so nonnegativity suffices
if $|c|>1/2$. Suppose $|c|\le1/2$. Measuring $B$ in the old state
produces the outcomes and post-measurement states
\[
 P_\varepsilon=\frac{I+\varepsilon B}{2},\qquad
 p_\varepsilon=\Tr(P_\varepsilon D)=\frac{1+\varepsilon c}{2}
 \ge\frac14,\qquad
 D_\varepsilon=\frac{P_\varepsilon D P_\varepsilon}{p_\varepsilon}.
\]
The state $D_\varepsilon$ makes $\varepsilon B$ equal to one with
certainty. Its cost as a trial state for the tilted system can be
bounded using only the two transverse terms at the endpoints.

Write $S(A)=-\Tr A\log A$ and
$h(A\mid D)=\Tr A(\log A-\log D)$ for entropy and relative entropy
of density matrices, with $0\log0=0$ and the second state positive
definite. Nonnegativity of $h$ follows by applying
$x\log(x/y)\ge x-y$ to eigenvalues of the two states with weights
given by squared inner products of the corresponding eigenvectors.
Let $D'=\sum_\varepsilon p_\varepsilon D_\varepsilon=(D+BDB)/2$.
Then $S(D')\ge S(D)$, since the difference equals the average of
$h(D\mid D')$ and $h(BDB\mid D')$. The two blocks of $D'$ have
orthogonal supports, so
$S(D')=H(p)+\sum_\varepsilon p_\varepsilon S(D_\varepsilon)$ with
$H(p)=-\sum_\varepsilon p_\varepsilon\log p_\varepsilon$. Consequently
\begin{align*}
 \sum_\varepsilon p_\varepsilon h(D_\varepsilon\mid D)
 &= S(D)-S(D')+H(p)+\Tr((D'-D)K)\\
 &\le \log 2+2\beta\Gamma .
\end{align*}
Here $\Tr((D'-D)K)=\Tr(D(BKB-K))/2
=\beta\Gamma\av{X_i+X_j}$. Because $p_\varepsilon\ge1/4$, the
\emph{uniform} sign average of the relative entropies is at most
$2\log 2+4\beta\Gamma$.

By monotonicity of $f_\varepsilon$ and nonnegativity of the relative
entropy of $D_\varepsilon$ with respect to the tilted state,
\[
 s f_\varepsilon(s)\ge
 \log\frac{\mathcal Z_\varepsilon(s)}{\mathcal Z_\varepsilon(0)}
 \ge s-h(D_\varepsilon\mid D).
\]
Indeed the log density of the tilted state differs from $\log D$
by $s\varepsilon B$ minus the displayed log ratio.
Putting $s=\beta|J|$, averaging uniformly over signs, dividing by
$\beta$ and averaging over the magnitude yields
\[
 \E[|J|\bar f(\beta|J|)]\ge
 a-2\beta^{-1}\log2-4\Gamma=U\ge U(1-4c^2).
\]
This proves the second line of \eqref{eq:kL}.
\end{proof}

At $\Gamma=0$ one may see the first estimate directly. For
$t_J=\tanh(\beta J)$ the new correlation is $(c+t_J)/(1+ct_J)$.
Sign averaging gives
\[
 \E_J[J\av{B}_{\rm new}]
 =\E_J\frac{J t_J(1-c^2)}{1-c^2t_J^2}
 \ge u(1-c^2).
\]
Thus the same argument below treats the classical and quantum systems.

Taking $r=\beta$ in \eqref{eq:constants} shows that at $\Gamma=0$
it suffices for \eqref{eq:first} to have
$\beta u>\E\log\cosh(\beta J)+\lambda^{-1}\log2$.

\section{A lower tail bound after deleting short cycles}\label{sec:tail}

\subsection{The graph and the weighted overlap}

Let $n\ge16$ be divisible by four and put
$m=\lambda n$, $g=\lfloor(\log_2 n)/2\rfloor$. Give each of $n$
vertices three labelled half-edges and permute the $3n$ half-edges
uniformly at random. Read the first $2m$ entries as $m$ successive
ordered pairs. For $0\le j\le m$ form the raw multigraph of the first
$j$ pairs. From it delete simultaneously every edge lying on any
cycle of length at most $g$, including loops and pairs of parallel
edges as cycles of lengths one and two. Write $F_j$ for the retained
graph, with all $n$ vertices. It is simple and has girth greater than
$g$. The deletion rule is applied afresh to each raw multigraph.
In particular, permuting the order of the $j$ pairs leaves $F_j$
unchanged.

A half-edge is unused if it has yet to occur in a pair. Deleting an edge
never returns its half-edges to the unused set $\mathcal U_j$. With
$v(s)$ the vertex of half-edge $s$, set
\begin{equation}\label{eq:Y}
 S_j=\frac1{3n}\sum_{s\in\mathcal U_j}
 Z_{v(s)}^{(1)}Z_{v(s)}^{(2)},\qquad
 Y_j=\E_J\av{S_j^2}_{\otimes,F_j} .
\end{equation}
Assign independent standard Gaussian bonds to proposals independently
of the permutation and use only the retained ones. The expectation in
$Y_j$ integrates out all the bonds, so $Y_j$ depends only on the first
$j$ pairs. Expanding the square gives
\[
 Y_j=\frac{1}{(3n)^2}\sum_{s,t\in\mathcal U_j}
       \E_J\av{Z_{v(s)}Z_{v(t)}}_{F_j}^2 \le Q(F_j).
\]
The inequality uses nonnegativity of each summand and the bound $1/n$
on each vertex weight in $S_j$. After $m$ proposals the fraction of
unused half-edges is still $\alpha=1-2\lambda/3=1/6$.
The choice $1<\lambda<3/2$ serves two purposes. The first inequality
gave $v<a$, and the second leaves a positive fraction of half-edges
for testing the overlap.

\begin{proposition}[Lower tail over the random pairing]\label{prop:tail}
Fix an admissible pair and $L$ from \eqref{eq:kL}. Put
$\rho=\E e^{-4\beta |J|}$. For every $t\ge0$,
\begin{equation}\label{eq:tail}
 \limsup_{\substack{n\to\infty\\4\mid n}}\Prob(Y_m\le t)
 \le \frac{t}{\rho\alpha^2 L}.
\end{equation}
Here the probability is over the permutation alone.
\end{proposition}

Before proving the proposition, we record how little a single bond can
reduce the mean of a nonnegative diagonal observable. In a quantum
system this comparison uses a positive representation of the trace.

\begin{lemma}[Comparison of spin paths]\label{lem:paths}
At fixed bonds, the Gibbs expectation of a diagonal observable can be
computed at time zero on periodic spin paths $\sigma(t)$, $0\le t\le1$,
with a positive probability measure. Inserting one bond of strength
$J$ between $i$ and $j$ multiplies the unnormalized path measure by
\begin{equation}\label{eq:pathweight}
 w=\exp\left(\beta J\int_0^1 \sigma_i(t)\sigma_j(t)\,dt\right).
\end{equation}
For two replicas the expectation of any nonnegative diagonal observable
after insertion is at least $e^{-4\beta|J|}$ times its old expectation.
\end{lemma}

\begin{proof}
Expand $e^{\beta M+\beta\Gamma\sum_i X_i}$ in the transverse term
by iterating the integral formula for an exponential perturbation.
Between $h$ successive flips, at ordered times
$0<t_1<\dots<t_h<1$, the diagonal factors are
$e^{\beta(t_{a+1}-t_a)M}$ with $t_0=0$ and $t_{h+1}=1$.
Each flip of site $i_a$ contributes the matrix $X_{i_a}$ with
coefficient $\beta\Gamma\,dt_a$. In the $Z$ basis, taking the trace
sums the initial spin configurations and requires the final
configuration to equal the initial one. Each site therefore flips
an even number of times. The diagonal factors together contribute
$\exp(\beta\int_0^1 M(\sigma(t))\,dt)$. All weights are nonnegative,
and the series for the trace is bounded by
$2^N\exp(\beta\sum_e|J_e|+N\beta\Gamma)$ by the ordered simplex
volumes $1/h!$. Inserting a diagonal observable at the trace origin
evaluates it at the initial configuration. Normalization gives the
claimed probability law, including constant paths when $\Gamma=0$.

The change in the diagonal exponent gives \eqref{eq:pathweight}.
Both $w$ and its old mean lie in $[e^{-\beta|J|},e^{\beta|J|}]$.
Thus the normalized density ratio is at least $e^{-2\beta|J|}$
per path. Multiplying the two ratios proves the comparison.
\end{proof}

\newpage
\begin{proof}[Proof of Proposition~\ref{prop:tail}]
Write $A=\{Y_m\le t\}$. Let $O$ be the event that the last proposed
endpoints have distance at least $g$ in the raw multigraph of the first
$m-1$ pairs, with infinite distance allowed. Conditional on that prefix,
the last pair is uniform without replacement among
\[
 W=3n-2(m-1)=n/2+2
\]
unused half-edges. Once the first endpoint is chosen, at most
$1+3(2^{g-1}-1)$ vertices are within distance $g-1$, each with at
most three unused half-edges. Hence $\Prob(O^c)=O(2^g/n)=o(1)$,
uniformly in the prefix.

On $O$, the new edge lies on no short cycle and creates no change in
the deletion status of earlier edges. On $O^c$ the last edge is
deleted, although earlier edges may also be deleted. We use the
insertion estimate only on $O$.

\medskip
\noindent\emph{Exchangeability on the final event.}
For proposal $h$ let $T_h$ be its contribution to the thermal mean
$\av M_{F_m}$ in the final graph, with $T_h=0$ for a deleted edge.
Both $A$ and the final deletion rule are invariant under permutations
of the $m$ proposals. Consequently, denoting joint expectation over
pairing and bonds by $\E$, \eqref{eq:budget} gives
\[
 \E[\ind_A T_m]
 =m^{-1}\E[\ind_A\av M_{F_m}]\le v\Prob(A).
\]
Indeed, conditional on the permutation, $A$ is fixed and the retained
graph has at most $m$ edges.

For every proposed pair, define $c$ as its endpoint correlation in
$F_{m-1}$ with the old bonds fixed, using $c=1$ for coincident
endpoints. Write $\E_{\rm old}$ for expectation over these old bonds.
On $O$ the endpoints are distinct and the new bond is independent.
Lemma~\ref{lem:bond} bounds its mean contribution below by
$v+kL-k\E_{\rm old}c^2$ after also averaging the old bonds.
On $O^c$ the contribution is zero. Comparison with the last display gives
\begin{equation}\label{eq:lower1}
 kL\Prob(A)\le
 k\E[\ind_{A\cap O}\E_{\rm old} c^2]+(v+kL)\Prob(A\cap O^c).
\end{equation}

\medskip
\noindent\emph{Returning to the prefix.}
Conditioning on $A$ could bias the endpoints of the last proposal.
To remove this dependence, on $O$ apply Lemma~\ref{lem:paths} to
$S_{m-1}^2$ and average the new bond. Going from $S_{m-1}$ to $S_m$
removes two terms of absolute size $1/(3n)$. Both sums have absolute
value at most one on each configuration pair. Thus the squares differ
by at most $4/(3n)$, and
\[
 Y_m\ge \rho Y_{m-1}-4/(3n)
 \quad\text{on }O.
\]
It follows that $A\cap O$ is contained in the prefix event
$B_t=\{Y_{m-1}\le z\}$, where $z=(t+4/(3n))/\rho$.

Since squared correlations are nonnegative, we may enlarge the event
in the first term of \eqref{eq:lower1} to $B_t$. Conditional on the
prefix, the average of $\E_{\rm old}c^2$ for two independent uniform
unused half-edges is exactly $(3n/W)^2Y_{m-1}$. With probability $1/W$
these draws select the very same half-edge and the squared correlation
is one. All other values are at most one, so sampling without replacement
can only decrease the average. Therefore
\[
 \E[\ind_{A\cap O}\E_{\rm old}c^2]
 \le \E[\ind_{B_t}(3n/W)^2Y_{m-1}]
 \le (3n/W)^2 z .
\]
Substitute in \eqref{eq:lower1} and use $W/(3n)\to\alpha$ and
$\Prob(O^c)\to0$. Dividing by $kL$ proves \eqref{eq:tail}.
\end{proof}

\section{Selection, connectivity and a cyclic cover}\label{sec:graphs}

\begin{proof}[Proof of Theorem~\ref{thm:main}]
Enumerate the prescribed parameter set by $i$ starting at one. For
each pair choose $L_i$ as in \eqref{eq:kL}, write
$\rho_i=\E e^{-4\beta_i|J|}$ and put
\[
 t_i=2^{-i-2}\rho_i\alpha^2L_i>0.
\]
For each fixed finite initial segment, the union bound and
Proposition~\ref{prop:tail} show that the limsup of the probability of
any failure $Y_m(\beta_i,\Gamma_i)\le t_i$ in that segment is at most
$\sum_{i\ge1}2^{-i-2}=1/4$. Hence for each $\ell$ we may choose a
strictly increasing size $n=n_\ell$ divisible by four and a deterministic
pairing satisfying all the first $\ell$ requirements, or the entire
list if it is shorter. Each fixed requirement now holds eventually.
The disorder remains independent and Gaussian on the selected graph.

\medskip
\noindent\emph{Connecting the components.}
Keep the components of $F_m$ that contain at least one unused half-edge.
For each such component choose one unused half-edge and use it to attach
the component by a single bridge to its own vertex of a fresh $n$-cycle.
There are $n/2$ unused half-edges, so the cycle has enough vertices.
Each attachment respects the degree bound at both ends. The resulting
graph $G_\ell$ is connected and simple, has between $n$ and $2n$ sites,
and has girth greater than $g$. Give all new edges independent bonds.

For a kept component $C$, let $S_C$ be its part of $S_m$, retaining
the original weights even at the attachment site. In $F_m$ the
one-point means of $Z_i$ vanish by simultaneous spin reversal within
each component, implemented by the product of its $X_i$ matrices.
Distinct components are independent at fixed bonds. Thus
\[
 Y_m=\sum_C \E_J\av{S_C^2}_{\otimes,C}.
\]
For each $C$ separately, remove just its bridge from $G_\ell$. The
component is now isolated and the mean of $S_C^2$ is its original
one. Restoring the bridge and averaging its bond costs at most a
factor $\rho$ in the lower bound by Lemma~\ref{lem:paths}. All terms
arising from distinct components in the mean of $(\sum_C S_C)^2$ are
nonnegative, since each is a nonnegative multiple of a squared
correlation. The site weights in $\sum_C S_C$ are at most $1/n$,
whereas the uniform site weights in $G_\ell$ are at least $1/(2n)$.
Comparing term by term yields
\begin{equation}\label{eq:connected}
 Q(G_\ell)\ge\frac14\E_J
 \av{\big(\textstyle\sum_C S_C\big)^2}_{\otimes,G_\ell}
 \ge\frac{\rho}{4}Y_m .
\end{equation}
The bound uses only one bridge comparison per summand. In particular, the
lower limit at pair $i$ is at least $\rho_i t_i/4>0$.

\medskip
\noindent\emph{The covering graph.}
Call the vertices on the fresh cycle anchors. A group consists of an
anchor together with the component attached there, if any. Repeat this
ordered sequence of $n$ groups $n$ times around a single cycle of
length $n^2$, with independent bonds on every edge of the resulting
graph $H_\ell$. The graph again meets the degree, connectivity and
girth conditions. Projection of the cycle modulo $n$, together with
the natural projection of each attached component, is an $n$-sheeted
cover of $G_\ell$.

A uniform root upstairs projects to a uniform root downstairs. Paths
from the projected root lift uniquely once its preimage is fixed,
so the radius-$r$ ball maps onto the corresponding ball downstairs.
A collision in this ball would give a closed walk downstairs of length
at most $2r$ whose lift changes sheets. An edge downstairs missing
between the corresponding vertices upstairs would likewise give such
a walk of length at most $2r+1$. Any excursion from the cycle into a
component returns through the same bridge. A walk changing sheets
must therefore wind nontrivially around the cycle and have length at
least $n$. This proves equality of rooted induced balls for
$2r+1<n$. For each fixed radius the degree bound leaves only finitely
many rooted ball types. Diagonal subselection gives convergence of
their probabilities for every radius, with identical limits on both
sequences. These consistent probabilities define the common local
weak limit.

\medskip
\noindent\emph{Decay along the long cycle.}
Fix any finite $\beta,\Gamma\ge0$. The groups in $H_\ell$ can have
arbitrary internal correlations. We control the effect of the bonds
between them by expanding only the cycle factors in the spin path
law of Lemma~\ref{lem:paths}. For each cycle edge $e$ with path
weight $w_e$ from \eqref{eq:pathweight}, write
\[
 w_e=e^{-\beta|J_e|}+\big(w_e-e^{-\beta|J_e|}\big).
\]
Both terms are nonnegative. Call the edge open when the second
term is used. In the resulting joint law of paths and edge choices,
conditional on the paths and the bonds, openings are independent with
probabilities
\[
 1-e^{-\beta|J_e|}/w_e\le 1-e^{-2\beta|J_e|}.
\]
Conversely, conditional on the choices and the bonds, simultaneously
reversing all spin paths in any connected cluster of groups joined by
open edges preserves the measure. In fact all internal spin products
and flip times are unchanged, and closed edges carry constant weights.
For sites $x,y$ in different clusters, this symmetry makes the
conditional correlation zero. Thus $|\av{Z_x Z_y}|$ is bounded by
the connection probability of their groups at fixed bonds. Its square
satisfies the same bound.

If the two distinct groups are separated by arcs of lengths $j$ and
$n^2-j$, connection requires one of these arcs to be entirely open.
The conditional independence bound holds uniformly in the paths.
Averaging the resulting products over independent bonds gives
\[
 \E_J\av{Z_x Z_y}^2\le p^j+p^{n^2-j},
 \qquad p=1-\E e^{-2\beta|J|}<1 .
\]
Each group has size at most $n+1$. For fixed $x$, bound correlations
within its group by one and sum the two geometric series over the
other groups. Since $H_\ell$ has at least $n^2$ vertices,
\[
 Q(H_\ell)\le
 \frac{n+1}{n^2}\left(1+\frac{2p}{1-p}\right)\longrightarrow0 .
\]
This argument applies at every fixed finite pair without any further
subselection. Finally \eqref{eq:qerror} transfers both conclusions
to $Q_{\rm rep}$ and $Q_{\rm site}$.
\end{proof}

\paragraph*{The classical calculation.}
At $\Gamma=0$ there is a direct way to see the two effects of the
cycle. First, for a component with a single bridge, summing over
the rest of the graph gives a factor independent of the spin at
the attachment site by spin reversal. Its marginal is unchanged.
Thus in \eqref{eq:connected} one can omit $\rho$.

Second, summing over all attached components leaves the ordinary
Ising model on the cycle. Conditional on the anchor spins, different
groups are independent, and the conditional mean of any spin is a
constant of absolute value at most one times its anchor spin, again
by reversal. For distinct groups it suffices to bound their anchor
correlation. Write $b_1,b_2$ for the two products of $\tanh(\beta J_e)$
along the arcs between the anchors. Expanding each bond factor as
$\cosh(\beta J_e)(1+\sigma_i\sigma_j\tanh(\beta J_e))$ gives the
correlation $(b_1+b_2)/(1+b_1b_2)$. Only the empty and full cycle
survive the spin sum in the denominator, and only the two arcs survive
in the numerator. Its absolute value is at most $|b_1|+|b_2|$.
For opposite signs this follows from $(s-d)/(1-sd)\le s$ for
$0\le d\le s<1$, taking $s$ to be the larger magnitude.
With $q=\E\tanh^2(\beta J)<1$, the mean squared correlation is at
most $2(q^j+q^{n^2-j})$ for arc lengths $j,n^2-j$. The same row
sum as above gives
\[
 Q(H_\ell)\le\frac{n+1}{n^2}\left(1+\frac{4q}{1-q}\right).
\]
For positive transverse field the bridge can couple entire spin
paths. The single-bond comparison and the expansion on cycle edges
avoid the need for a scalar formula for the anchor correlation.

\newpage
\paragraph*{Author's note.}
OpenAI Codex developed the arguments and drafted the paper at the author's
direction. Separate Codex reviewers checked the underlying proof notes.
The cited theorems are used as stated. This working paper has not undergone
human peer review. It is distributed under
\href{https://creativecommons.org/licenses/by/4.0/}{CC BY 4.0}.

\end{document}